\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={A cubic reduction for strong monodromy and sharp stabilization of generalized jets}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\definecolor{ink}{HTML}{174D66}
\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Crit}{Crit}

\title[Cubics and strong monodromy]{A cubic reduction for strong monodromy and sharp stabilization of generalized jets}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We reduce the strong monodromy conjecture for all polynomial ideals
to cubics whose leading form is a sum of disjoint squarefree monomials.
The reduction preserves pole orders and translates the Bernstein--Sato
polynomial up to a single linear factor. For any prescribed $d$ these
cubics can have factorial terminal coefficient fibres over every finite
local algebra of embedding dimension at most $d$, in every characteristic.
We prove the sharp stabilization theorem behind the construction.
Adding $e^d$ disjoint products of $e$ new variables to any polynomial
gives rational singularities in characteristic zero and strong
$F$-regularity in positive characteristic, at all lengths and target values. For degrees in a divisibility chain
we give an exact reciprocal-sum test.
We recover solution counts from two fibres, transport exponential
sums and twisted zeta functions, and realize arbitrary generalized
jets as fixed subschemes of common critical schemes of scalar cubics.
\end{abstract}
\maketitle
\tableofcontents

\section{How regular can a universal cubic be?}
The strong monodromy conjecture for arbitrary polynomial ideals
is equivalent to its restriction to a class of cubics with prescribed top form. Their
top forms are sums of disjoint monomials. Even the lower-degree terms
can be required to include enough independent hyperbolic pairs to
make all coefficient fibres factorial and terminal up to any prescribed
embedding dimension. Theorem~\ref{thm:main} gives this reduction,
Theorem~\ref{thm:count} recovers the original counting problem from
two fibres, and Theorem~\ref{thm:phases} treats oscillatory integrals.

Let $B$ be a finite local algebra over a field $k$ with residue field $k$.
The generalized jet scheme $J_B(X)$ represents the functor
$S\mapsto X(B\otimes_k S)$.
For $X$ given by polynomial equations, choosing a $k$-basis of $B$
turns those equations into ordinary scalar coefficient equations.

The number of independent products needed to regularize all fibres
has a sharp value. For degree $e$ and source embedding dimension $d$
it is $e^d$ for rational singularities, and $\max(3,e^d)$ for factorial
terminal fibres. The proof gives an explicit squarefree degeneration.
For unequal product degrees $n_1\mid\cdots\mid n_s$ we prove the
exact criterion $\sum_b n_b^{-d}\ge1$ for rational singularities
in characteristic zero and strong $F$-regularity in positive
characteristic (Corollary~\ref{mix:chain}).

Four ordinary products $x_jy_j$ suffice for rational
singularities over every finite local plane algebra. Three already suffice
for factoriality. For the algebra $k[s,t]/(s,t)^{10}$ the three-pair
quadric has a factorial coefficient ring whose spectrum fails log canonicity at its vertex
in every characteristic.
Example~\ref{ex:sharp-planar} gives the dimension obstruction.

General convolution theorems give eventual flatness with rational singularities in
characteristic zero \cite{GH}. Here the number of convolutions depends only on the degree
of the individual product and the embedding dimension, even when the length and the target
dimension grow. The lower bound uses the same sum of products with no residual polynomial.

\section{Factorial fibres over planar Artin algebras}\label{sec:planar}

Let $B$ be a finite local $k$-algebra with residue field $k$, maximal ideal
$\mathfrak m$, and length $L=\dim_k B$. Its embedding dimension is
$\dim_k\mathfrak m/\mathfrak m^2$. Write $J_B(X)$ for the scheme
representing $S\mapsto X(B\otimes_k S)$ on $k$-algebras. Choosing a
basis of $B$ identifies $J_B(\mathbb A^n)$ with $\mathbb A^{nL}$.
In this section the residual polynomial $G$ can have any degree.

\begin{theorem}\label{thm:planar}
Let $k$ be a field, let $B$ have embedding dimension at most two, and put
\[
 F(x,y,z)=\sum_{j=1}^r x_jy_j+G(z_1,\ldots,z_n),\qquad r\ge2.
\]
The map $J_B(F)$ is flat, and each geometric fibre is an integral complete
intersection of dimension $(n+2r-1)L$. Each geometric fibre has a unique
factorization domain as coordinate ring if $r\ge3$, or if $r=2$ and
$G$ is nonconstant.
\end{theorem}

\begin{lemma}\label{lem:planar-ideals}
If $k$ is algebraically closed and $B$ has embedding dimension at most
two, the variety of its ideals of colength $a\ge1$ has dimension at most
$a-1$, whenever it is nonempty.
\end{lemma}

\begin{proof}
Choose a surjection $k[s,t]\twoheadrightarrow B$ carrying $s,t$ into
$\mathfrak m$. Such a map exists because lifts of a basis of
$\mathfrak m/\mathfrak m^2$ generate $B$ as a $k$-algebra.
The ideals in question form a closed subvariety of the punctual Hilbert
scheme of length $a$ at the origin of the plane. We recall the dimension
bound using its matrix description \cite{BI}. A framed length-$a$
quotient gives two commuting nilpotent $a\times a$ matrices $S,T$ and
a vector $v$ cyclic for $k[S,T]$, namely the image of $1$.
Conversely, the kernel of $p\mapsto p(S,T)v$ determines the ideal.
The choices of frame over each ideal form a copy of
$\mathrm{GL}_a$.

For a fixed Jordan type of $S$, let $c$ be the dimension of its
centralizer algebra. The conjugacy class has dimension $a^2-c$.
The possible $T$ lie in a proper closed subset of this $c$-dimensional
vector space, since the identity is not nilpotent. Allowing $v$ to vary
adds at most $a$ parameters. The dimension after forgetting the frame
is therefore at most
\[
 (a^2-c)+(c-1)+a-a^2=a-1.
\]
There are only finitely many Jordan types. This argument applies in every
characteristic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
Work over an algebraically closed extension, fix a target $b\in B$ after
base change, and let $Y$ be its fibre. Write $D=(n+2r-1)L$.
On the open subset $U$ where some $x_j$ is a unit in $B$, the equation
solves for $y_j$. Hence $U$ is a smooth irreducible scheme of dimension
$D$: its projection to $(x,z)$ is a Zariski locally trivial affine bundle
of relative dimension $(r-1)L$ over the open set where
$(\overline x_1,\dots,\overline x_r)\ne0$. Here a bar denotes the residue
in $k$.

For a point outside $U$, put $I=(x_1,\ldots,x_r)\subset B$ and
$a=\dim_k B/I\ge1$. Once $I$ is fixed, the choices for $x$ lie in
$I^r$ and contribute at most $r(L-a)$ parameters. The map
\[
 B^r\longrightarrow B,\qquad y\longmapsto\sum_j x_jy_j
\]
has image $I$. Each nonempty solution space in $y$ has dimension
$(r-1)L+a$. Lemma~\ref{lem:planar-ideals} gives at most $a-1$ parameters
for $I$. Allowing all $z$ gives the bound
\begin{equation}\label{eq:planar-bound}
 \dim\{(x,y,z)\in Y:\dim_k B/(x_1,\ldots,x_r)=a\}
 \le D-(r-2)a-1.
\end{equation}
These parameter counts take place on the incidence variety of ideals
and generating tuples, where the multiplication map has constant rank.
If $G$ is nonconstant, the condition $b-G(z)\in I$ also gives
$G(\overline z)=\overline b$. This cuts the available $z$-parameters
by at least one.

The $L$ coordinate equations defining $Y$ in affine space give each
irreducible component dimension at least $D$. Inequality~\eqref{eq:planar-bound}
therefore makes $U$ dense in $Y$ for every $r\ge2$. The equations have
the expected height, so $Y$ is a complete intersection. Since $U$ is
integral and dense, the Cohen--Macaulay property implies that $Y$ is
integral. All geometric fibres have dimension $D$, and miracle flatness
applies to the morphism between the two affine spaces.

Under either factoriality hypothesis, $Y\setminus U$ has codimension at
least two. Serre's criterion gives normality. To compute the divisor
class group, invert the single coordinate $\overline x_1$. The resulting
ring is a Laurent polynomial ring, since $x_1$ is then invertible in
$B$ and $y_1$ can be eliminated. On $U$, the divisor
$\overline x_1=0$ is smooth and irreducible: it is an affine bundle
over the locus $\overline x_1=0$ where some other $\overline x_j$ is
nonzero. It has multiplicity one there. Since $Y\setminus U$ has
codimension at least two, its closure is the sole prime divisor over
$\overline x_1$ in $Y$, and it is principal as a Weil divisor.
The localization sequence for divisor class groups now gives
$\operatorname{Cl}(Y)=0$.
\end{proof}

\begin{corollary}\label{cor:terminal-jets}
In every characteristic, under either factoriality hypothesis
of Theorem~\ref{thm:planar}, every geometric fibre of every ordinary
jet map $J_m(F)$ has terminal singularities.
\end{corollary}

\begin{proof}
Write $B_m=k[t]/(t^{m+1})$ and let $Y$ be a geometric fibre over
$b\in B_m$, working over its algebraically closed coefficient field.
For each $e\ge0$, the functor of points identifies $J_e(Y)$ with the
fibre over $b\otimes1$ for the algebra
\[
 B_m\otimes_k k[u]/(u^{e+1})=k[t,u]/(t^{m+1},u^{e+1}).
\]
Its embedding dimension is at most two. Thus $J_e(Y)$ is normal for
every $e$, and $Y$ is a local complete intersection.
The jet criterion for terminal singularities gives the assertion
\cite[Corollary~3.5.38(iii)]{ISh}.
\end{proof}

Three split hyperbolic pairs are necessary for the uniform factoriality
assertion without a hypothesis on $G$. Already for $B=k$ and $G=0$,
the quadric $x_1y_1+x_2y_2=0$ has class group $\mathbb Z$. Indeed, its
complement of $x_1=0$ has Laurent polynomial coordinate ring. The
divisor of $x_1$ is the sum of the two prime divisors $(x_1,x_2)$ and
$(x_1,y_2)$, and the units on the complement are $k^*x_1^{\mathbb Z}$.
The localization sequence gives the asserted class group.

\section{Squarefree initial ideals and Frobenius splittings}\label{sec:frobenius}

For probes of arbitrary bounded embedding dimension, the coefficients
of the defining equation admit simultaneous leading terms. The indices
of those terms also specify a Frobenius splitting. We use the notation
$J_B$ of Section~\ref{sec:planar}.

\begin{theorem}\label{thm:artin-groebner}
Fix $d\ge1$ and let $B$ be any finite local $k$-algebra with residue
field $k$, length $L$, and embedding dimension at most $d$. For
\[
 F=\sum_{j=1}^r x_jy_j+G(z_1,\ldots,z_n),\qquad r\ge 2^d,
\]
every geometric fibre of $J_B(F)$ has a Gr\"obner basis of $L$ equations
whose leading monomials are pairwise relatively prime squarefree
quadrics. These fibres are integral complete intersections of dimension
$(n+2r-1)L$, and $J_B(F)$ is flat. In positive characteristic their
coordinate rings are strongly $F$-regular. They are unique factorization
domains when $r\ge\max(3,2^d)$.
\end{theorem}

\begin{proof}
Choose generators of the maximal ideal of $B$ modulo its square and
pad by zeros to obtain a presentation $k[t_1,\ldots,t_d]\twoheadrightarrow B$.
Use lexicographic order on the monomials of the source. The standard
monomials $t^i$, $i\in\Delta\subset\mathbb N^d$, give a basis of $B$,
and $\Delta$ is closed under coordinatewise decrease. If $t^\alpha$
occurs in the normal form of $t^it^j$, then either $i+j=\alpha$ or
$i+j$ is lexicographically larger than $\alpha$. For this finite set
of comparisons, choose a positive integral weight vector $w$ such that
$w\cdot(i+j)>w\cdot\alpha$ in every strict comparison. Successive
powers of a sufficiently large integer, in decreasing order, suffice.

Index $2^d$ of the split pairs by bit vectors
$\varepsilon\in\{0,1\}^d$. Write $X_{\varepsilon,i},Y_{\varepsilon,i}$
for the coefficients of $t^i$ in these coordinates. Assign the weights
\[
 \begin{aligned}
  \operatorname{wt}(X_{\varepsilon,i})&=
  M-Cw\cdot i-\lVert 2i+\varepsilon\rVert^2,\\
  \operatorname{wt}(Y_{\varepsilon,i})&=
  M-Cw\cdot i-\lVert 2i-\varepsilon\rVert^2 .
 \end{aligned}
\]
Here $C$ exceeds twice the largest squared norm appearing in the
formulas, and $M$ is large enough to make all displayed weights
positive. Give the remaining variables weight zero, and refine the
weight comparison by a monomial order, taking largest terms first.
The coefficient $H_\alpha$ of $t^\alpha$ in $F-b$, for any target
$b\in B$, has the unique leading term
\begin{equation}\label{eq:artin-leading}
 \operatorname{in}(H_\alpha)=
 X_{\varepsilon,i}Y_{\varepsilon,i+\varepsilon},\qquad
 \varepsilon=\alpha\bmod 2,\qquad
 i=(\alpha-\varepsilon)/2.
\end{equation}
In fact, the $C$-term favors $i+j=\alpha$ over each strict comparison.
For this fixed sum the identity
\[
 \lVert 2i+\varepsilon\rVert^2+\lVert 2j-\varepsilon\rVert^2
   =2\lVert\alpha\rVert^2+2\lVert i-j+\varepsilon\rVert^2
\]
has its minimum precisely at $j=i+\varepsilon$. Both indices belong
to $\Delta$ since each is bounded coordinatewise by $\alpha$. Their
product in $B$ is the standard monomial $t^\alpha$ with coefficient one.
All terms involving only the other split pairs or $G-b$ have weight
zero. For $d=1$, the two possibilities in~\eqref{eq:artin-leading}
are $X_{0,i}Y_{0,i}$ for coefficient $2i$ and $X_{1,i}Y_{1,i+1}$
for coefficient $2i+1$.

Distinct $\alpha$ give quadrics on disjoint variables. Buchberger's
product criterion proves the assertion about the initial ideal, and
the $L$ equations have height $L$. Write $R$ for the quotient of the
polynomial ring by $I=(H_\alpha:\alpha\in\Delta)$. Fix a nonzero bit
vector $\varepsilon$ and put $c=Y_{\varepsilon,0}$. No leading monomial
contains $c$, so multiplication by $c$ is injective on the standard
monomial basis of $R$. Inverting $c$ makes the corresponding $B$-valued
coordinate a unit, because $c$ is its residue and $\mathfrak m$ is
nilpotent. The equation solves for every coefficient of
$X_\varepsilon$. Hence $R[1/c]$ is a Laurent polynomial ring, which
proves that $R$ is a domain. The fibre dimensions give flatness by
miracle flatness.

If $d\ge2$, choose another nonzero bit vector $\eta\ne\varepsilon$ and
put $c'=Y_{\eta,0}$. For $d=1$, $r\ge3$, take for $c'$ the residue
coordinate of a third split pair. The leading monomials omit both
$c$ and $c'$. Adjoining $c$ to the Gr\"obner basis preserves the product
criterion, so $c'$ is regular on $R/(c)$. Moreover $(R/(c))[1/c']$
is a Laurent polynomial ring by elimination using the pair of $c'$.
It follows that $R/(c)$ is a domain. Nagata's criterion now gives
unique factorization in $R$.

Suppose finally that the coefficient field is algebraically closed of
characteristic $p>0$. Write $S$ for the ambient polynomial ring and
$P=\prod_{\alpha\in\Delta} H_\alpha$. Every variable in the leading
monomial of $cP^{p-1}$ has exponent at most $p-1$. Choose the monomial
$h$ for which
\[
 \operatorname{in}(hcP^{p-1})=\prod_{v}v^{p-1},
\]
where $v$ ranges over all variables of $S$. The polynomial Cartier trace
$T:F_*S\to S$ sends this leading term to $1$. Each other monomial on
which $T$ is nonzero would be a proper multiple of the leading term.
Consequently $T(F_*(hcP^{p-1}))=1$. As $P^{p-1}I\subset I^{[p]}$,
the map $T\circ F_*(hP^{p-1}\cdot -)$ descends to $F_*R\to R$ and
sends $F_*c$ to $1$. Since $R[1/c]$ is regular, the one-element
criterion for strong $F$-regularity applies \cite[Lemma~3.6]{TW}.
\end{proof}

\begin{corollary}\label{cor:artin-terminal}
In every characteristic, if $r\ge2^{d+1}$, every geometric
fibre of $J_B(F)$ in Theorem~\ref{thm:artin-groebner} has terminal
singularities.
\end{corollary}
\begin{proof}
For any $e\ge0$, adjoining $u$ with $u^{e+1}=0$ increases the embedding
dimension by at most one. The ordinary $e$-jet scheme of the fibre is
the fibre over $b\otimes1$ for $B\otimes_k k[u]/(u^{e+1})$.
Theorem~\ref{thm:artin-groebner} gives its normality, and the terminal
jet criterion applies \cite[Corollary~3.5.38(iii)]{ISh}.
\end{proof}

\section{Iterated jets of homogeneous hypersurfaces}\label{sec:mustata}

Musta\c{t}\u{a}'s Question~5.10 in \cite{EM} asks whether every
$s$-fold iterated jet scheme of an isolated homogeneous hypersurface
singularity of degree $D$ in $n\ge D^s$ variables is irreducible.
The bound $n\ge D^s$ is necessary even for pure dimensionality
\cite[Proposition~5.8]{EM}. The case $s=2$ for a very general equation
was obtained by Ishii, Sannai and Watanabe \cite{ISW}.

\begin{theorem}\label{thm:iterated-general}
Fix $s,D\ge2$. In every characteristic, if $n\ge D^s$, all $s$-fold
iterated jet schemes of a very general homogeneous hypersurface of
degree $D$ in $\mathbb A^n$ are integral complete intersections of
the expected dimension. This holds for the geometric generic
hypersurface as well. For $D=2$ it holds for every quadric smooth
away from the origin. For each fixed tuple of jet orders, the assertion
holds on a nonempty Zariski open set of equations.
\end{theorem}

The following disjoint products give a special fibre for each
tuple of jet orders. The same calculation works for every finite source.

\begin{lemma}\label{lem:separated-products}
Let $D\ge2$, $a\ge1$, and let $B$ be a finite local $k$-algebra with
residue field $k$, embedding dimension at most $a$, and length $L$.
In $D^{a+1}$ variables, indexed by $\varepsilon\in\{0,\ldots,D-1\}^a$
and $1\le j\le D$, put
\[
 P=\sum_{\varepsilon}\prod_{j=1}^D X_{\varepsilon,j}.
\]
One may add any $G$ in independent variables. Every geometric fibre
of $J_B(P+G)$ is an integral complete intersection of the expected
dimension. Its $L$ coefficient equations have pairwise relatively prime
squarefree leading monomials of degree $D$. Every such fibre is strongly
$F$-regular in positive characteristic and has rational singularities
in characteristic zero. It has canonical singularities in every characteristic.
\end{lemma}

\begin{proof}
Use the standard monomials $t^i$, $i\in\Delta$, and the vector $w$
from Theorem~\ref{thm:artin-groebner}, choosing $w$ for the finite
comparisons between the sum of $D$ exponents and the exponents in
its normal form. Write $X_{\varepsilon,j,i}$ for the coefficient at $t^i$.
Define the vectors
\[
 b_{\varepsilon,j,h}=\mathbf 1_{j\le\varepsilon_h}
 \quad(1\le h\le a),\qquad
 \tau_{\varepsilon,j}=\varepsilon-D b_{\varepsilon,j}.
\]
Thus $\sum_{j=1}^D\tau_{\varepsilon,j}=0$. Give
$X_{\varepsilon,j,i}$ weight
$M-Cw\cdot i-\lVert Di+\tau_{\varepsilon,j}\rVert^2$ and give
the variables of $G$ weight zero. Take $C$ larger than $D$ times the
largest squared norm, and choose $M$ so that all the weights in the
product blocks are positive. At coefficient $\alpha$, the largest
terms then satisfy $\sum_j i_j=\alpha$. The identity
\[
 \sum_{j=1}^D\lVert D i_j+\tau_{\varepsilon,j}\rVert^2
 =D\lVert\alpha\rVert^2+
 \sum_{j=1}^D\lVert D i_j+\tau_{\varepsilon,j}-\alpha\rVert^2
\]
selects a unique leading term. Indeed, writing
$\alpha=Dq+\varepsilon$ coordinatewise gives
\[
 \prod_{j=1}^D X_{\varepsilon,j,\,q+b_{\varepsilon,j}} .
\]
Every indicated index is bounded coordinatewise by $\alpha$ and
belongs to $\Delta$. Distinct $\alpha$ give disjoint sets of variables.

Take $\varepsilon_*=(D-1,\ldots,D-1)$. For $j<D$, none of the
variables $X_{\varepsilon_*,j,0}$ occurs in the leading terms. The
standard monomial basis therefore makes their product
$c=\prod_{j<D}X_{\varepsilon_*,j,0}$ a nonzerodivisor. Inverting $c$
makes the first $D-1$ coordinates of this block units in $B$ and
eliminates the last coordinate. Consequently the localized ring is
a localization of a polynomial ring, which proves integrality.
The product criterion gives the complete intersection assertion. In
characteristic $p$, complete the leading term of
$c(\prod_{\alpha}H_\alpha)^{p-1}$ to $\prod_v v^{p-1}$ as in
Theorem~\ref{thm:artin-groebner}; here $H_\alpha$ denotes the coefficient
equation. The same Cartier trace sends $F_*c$ to $1$ and the localization
at $c$ is regular. This proves strong $F$-regularity.

In characteristic zero, spread out the structure constants, the
polynomials, and the target over a finitely generated
$\mathbb Z$-algebra. After localization the chosen basis, the
nilpotence of the augmentation ideal, and its generation by $a$
elements persist in the fibres. The preceding construction proves
strong $F$-regularity on the geometric fibres in positive characteristic.
These rings are
$F$-rational, so the characteristic-zero fibre has rational singularities
\cite[Theorem~3.23]{TW}. Since it is Gorenstein, it is canonical.
In positive characteristic, strong $F$-regularity implies Kawamata log
terminal singularities \cite[Theorem~3.3]{HW}, and the Gorenstein
property makes all discrepancies integral. This gives canonicity in
every characteristic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:iterated-general}]
Take $a=s-1$ and fix nonnegative orders $m_1,\ldots,m_s$. For the
first $s-1$ orders use
\[
 B=k[t_1,\ldots,t_{s-1}]/(t_1^{m_1+1},\ldots,t_{s-1}^{m_{s-1}+1}).
\]
The polynomial of Lemma~\ref{lem:separated-products} occupies $D^s$
variables. Use unused coordinates as affine factors when $n>D^s$.
For this equation the first $s-1$ jet operations produce a canonical
local complete intersection. Its ordinary jets of every order are
irreducible by the jet criterion in arbitrary characteristic
\cite[Corollary~3.5.38(ii)]{ISh}. They are integral complete
intersections of expected dimension, since they have the expected
number of equations and are generically smooth.

For the given orders put $L'=\prod_{i=1}^s(m_i+1)$. In the
$L'n$ coefficient variables, the $L'$ equations attached to a
homogeneous form all have degree $D$. Projectivizing them gives a
projective family over the affine space of forms. The special fibre
just constructed is a geometrically integral complete intersection of
dimension $L'(n-1)-1$. Upper semicontinuity of fibre dimension and
the height bound give this dimension throughout an open neighbourhood.
The fibrewise complete intersection criterion gives flatness there.
After shrinking once more, the projective fibres are geometrically
integral by openness of geometric integrality for flat proper families.
Their affine cones are integral as well: the $L'$ homogeneous
equations have the expected height, so their quotients are
Cohen--Macaulay of positive dimension and have no embedded component
at the vertex. This proves the assertion on an open set for these
orders. Intersecting the opens for the countably many tuples gives
the assertion for very general forms over any uncountable algebraically
closed field, as well as for the geometric
generic form.

For $D=2$, a quadratic form in $n\ge2^s$ variables defining a quadric
smooth away from the origin contains $\lfloor n/2\rfloor$ split
hyperbolic pairs over an algebraic closure. In characteristic two and
odd dimension the remaining one-dimensional form is a nonzero square.
In particular there are at least $2^{s-1}$ split pairs. Its remaining
coordinates give the independent polynomial $G$ in
Lemma~\ref{lem:separated-products}. The argument with $B$ therefore
applies to each such quadric and every tuple of orders.
\end{proof}

\section{The sharp threshold for Frobenius regularity}\label{sec:sharp}

Total-degree truncations show failure of log canonicity
below this count even at expected height.

\begin{theorem}\label{thm:sharp}
Fix $d\ge1$ and $e\ge2$. For polynomials
\[
 F=\sum_{j=1}^r \prod_{\ell=1}^e x_{j,\ell}+G(z)
\]
in disjoint sets of displayed variables, the least $r$ that guarantees
strong $F$-regularity of every geometric fibre over every finite local
coefficient algebra of embedding dimension at most $d$ in positive
characteristic is $e^d$. This is also the least number that guarantees
an expected-dimensional complete intersection with $F$-pure fibres.
In every characteristic the least number that guarantees
expected-dimensional complete intersections with log canonical
singularities, or with Kawamata log terminal singularities, is $e^d$. The lower bound
holds with $G=0$ and
the target zero, over the truncated polynomial algebras below.
\end{theorem}

\begin{proof}
The positive-characteristic upper bounds follow from
the disjoint leading monomials and splitting in Section~\ref{sec:mustata}.
The local Gorenstein rings have Cartier index one, so strong
$F$-regularity implies Kawamata log terminal singularities in
positive characteristic \cite[Theorem~3.3]{HW}. For the characteristic-zero upper
bound, spread out the field, the coefficient algebra with its augmented
multiplication table, the polynomial, and the target value over a
finitely generated integral coefficient ring. After localization a
basis of the finite algebra and generators of its augmentation ideal
modulo its square persist. Nilpotence of this ideal and the residue
field condition persist by the same multiplication identities.
Over every closed point of this localization the geometric fibres are
strongly $F$-regular by Section~\ref{sec:mustata}.
The characteristic-zero ring is a normal complete intersection, hence
Gorenstein, and strong $F$-regular type gives Kawamata log terminal
singularities \cite{HW}.

Fix $1\le r<e^d$ and take
\[
 B=k[s_1,\ldots,s_d]/(s_1,\ldots,s_d)^{m+1},\qquad
 \Delta=\{\alpha\in\mathbb N^d:|\alpha|\le m\},\qquad
 L=\binom{m+d}{d}.
\]
Here $|\alpha|=\sum_i\alpha_i$. Let $Y$ be the zero fibre over $B$ for
$\sum_{j=1}^r\prod_{\ell=1}^e x_{j,\ell}$. In the scalar coordinates
$X_{j,\ell,\beta}$ its $L$ equations are
\[
 H_\alpha=\sum_{j=1}^r\ \sum_{\beta_1+\cdots+\beta_e=\alpha}
                 \prod_{\ell=1}^e X_{j,\ell,\beta_\ell}.
\]
Their common zero set contains a nonempty open chart on which
$X_{1,\ell,0}$ for $1\le\ell<e$ are invertible. The first $e-1$
factors of the first product are then units in the coefficient algebra.
Eliminating all coefficients of $x_{1,e}$ gives a smooth chart of
dimension $D=(er-1)L$. If the ideal has height less than $L$, there is
also a component of dimension greater than $D$. Every component of
this homogeneous cone contains the origin. Its local ring there is
therefore not a domain, which rules out strong $F$-regularity.
At height $L$ the displayed equations form a regular sequence.

For an integer $1\le a\le m$, put
\[
 S=\sum_{\alpha\in\Delta}|\alpha|=\frac{dm}{d+1}L,\qquad
 U=\sum_{\beta\in\Delta}(a-|\beta|)_+=\binom{a+d}{d+1}.
\]
The second identity sums the sizes of the sets $|\beta|\le h$ over
$0\le h<a$. For fixed $r,d$, choose $a=\lfloor m r^{-1/d}\rfloor$.
Then, as $m\to\infty$,
\[
 eaL-erU-S=
 \frac{d}{d+1}\bigl(er^{-1/d}-1\bigr)mL+O(L)>0.
 \tag{*}
\]
For $r=1$, this choice is $a=m$ and the same inequality holds.

In characteristic $p$, write $P=\prod_{\alpha\in\Delta}H_\alpha$,
and let $\mathfrak n$ be the coordinate maximal ideal at the origin.
For each fixed factor position $\ell$, a term of $P^{p-1}$ contains
$(p-1)L$ occurrences of its variables. The index degrees $|\beta|$
summed over all positions and occurrences equal $(p-1)S$. If the
term avoids $\mathfrak n^{[p]}$, each variable occurs at most $p-1$
times. For one position, the sum of its index degrees is at least
$(p-1)(aL-rU)$. Indeed, start with weight $a$ for each occurrence
and subtract at most $(p-1)(a-|\beta|)_+$ for each of the $r$
labels at index $\beta$. Summing this inequality over the $e$
positions makes the total exceed $(p-1)S$ by $(*)$.
Thus $P^{p-1}\in\mathfrak n^{[p]}$ in every positive characteristic.
At height $L$, the complete-intersection form of Fedder's criterion
gives failure of $F$-purity at the origin \cite{TW}. This also
proves that $e^d$ is necessary for a choice of pairwise disjoint
monomials from the $L$ coefficient equations, by applying the same
weight bound with multiplicity one.

There is a direct discrepancy obstruction in every characteristic. Work on
$J_{K-1}(Y)$ for $K\ge ea$. Impose $u$-adic order at least
$(a-|\beta|)_+$ on each $X_{j,\ell,\beta}(u)$ modulo $u^K$.
The cost is $erU$ independent linear equations. The coefficient of
$s^\alpha$ in the sum of products now has $u$-adic order at least
$(ea-|\alpha|)_+$, because $\sum_\ell\beta_\ell=\alpha$ in each
term. Consequently at least $eaL-S$ of the
usual $KL$ scalar equations of $J_{K-1}(Y)$ vanish identically on
this linear space. The remaining equations have the zero solution.
The height bound gives
\[
 \dim J_{K-1}(Y)\ \ge\ KD+(eaL-S-erU)>KD .
\]
The obstruction can be centred at the origin in every characteristic.
Put $\delta=eaL-S-erU>0$, fix an integer $N>0$ and prescribe the
orders $N(a-|\beta|)_++1$ with $K=Nea+e$. This puts every jet in
$\pi_{K-1}^{-1}(0)$. The cost is $NerU+erL$, while at least
$N(eaL-S)+eL$ equations vanish identically. Therefore
\[
 \dim\pi_{K-1}^{-1}(0)\ge KD+N\delta-e(r-1)L>KD
\]
for sufficiently large $N$. On a normal local complete intersection,
ordinary discrepancies agree with Mather--Jacobian discrepancies.
The jet formula for the latter at a closed point gives
$\operatorname{mld}(0;Y)=\inf_{k\ge1}
(kD-\dim\pi_{k-1}^{-1}(0))$ in arbitrary characteristic
\cite[Remark~2.5 and Corollary~3.26]{IR}. Thus the expected-height
fibre, if normal, fails log canonicity at the origin.
\end{proof}

\begin{example}\label{ex:sharp-planar}
Take $e=d=2$, $r=3$, $m=9$, and $a=5$, so that $L=55$, $D=275$,
$S=330$, and $U=35$. For the ordinary split quadric in six variables
the zero fibre over $k[s,t]/(s,t)^{10}$ is a factorial complete
intersection by Theorem~\ref{thm:planar}. Its local ring at the origin
fails $F$-purity in every positive characteristic. Over every field,
\[
  \dim J_9(Y)\ \ge\ 10\cdot275+(550-330-210)=2760.
\]
In particular this factorial complete intersection fails log
canonicity at the origin in every characteristic, even though every ordinary jet fibre of the
original six-variable quadric is terminal in every characteristic by Theorem~\ref{thm:terminal-sharp}.
\end{example}

\section{The sharp terminal threshold}\label{sec:terminal}

\begin{theorem}\label{thm:terminal-sharp}
Fix $d\ge1$ and $e\ge2$. In every characteristic the least $r$ that
guarantees terminal singularities for every geometric fibre of
\[
 J_B(F),\qquad F=\sum_{j=1}^r\prod_{\ell=1}^e x_{j,\ell}+G(z),
\]
at every length and for every finite local coefficient algebra of
embedding dimension at most $d$ with residue field the ground field,
is $\max\{3,e^d\}$. At this threshold every geometric fibre is a
factorial complete intersection in arbitrary characteristic.
\end{theorem}

\begin{proof}
Suppose $r\ge\max\{3,e^d\}$ and work over the algebraically closed
coefficient field of a geometric fibre $Y=\Spec R$.
For $1\le h<e$, let $c_h$ be the residue coordinate of the $h$-th
factor of the first product. On inverting all $c_h$, its first $e-1$
factors become units, so elimination of its last factor exhibits
$R[1/(c_1\cdots c_{e-1})]$ as a localization of a polynomial ring.
We treat each divisor $D_h=V(c_h)$ independently.

Assign the second product block to the residue class
$\varepsilon_*=(e-1,\ldots,e-1)$ in
Lemma~\ref{lem:separated-products}. Its first $e-1$ residue
coordinates are absent from the leading monomials, because each
index $q+b_{\varepsilon_*,j}$ for $j<e$ is nonzero. Denote the
product of these residue coordinates by $v$. We arrange also that
$c_h$ is absent. If $e^d>2$, there is a nonzero residue class
$\eta\ne\varepsilon_*$: one can take $\eta=(1,0,\ldots,0)$ when
$d\ge2$, and $\eta=1$ when $d=1$ and $e\ge3$. Assign the first
product block to $\eta$ and permute its factors so that $c_h$ belongs
to position one. Since some coordinate of $\eta$ is positive,
$b_{\eta,1}\ne0$; position one's residue coordinate is absent from
all leading monomials. When $(e,d)=(2,1)$, assign the two residue
classes to two other blocks, using $r\ge3$. The entire first block
then has weight zero. In each case this choice of weights and labels
may be made anew for the fixed $h$.

The leading monomials of all coefficient equations $H_\alpha$ and
of $c_h$ are now pairwise disjoint and squarefree and avoid all
factors of $v$. Thus $R/(c_h)$ is a complete intersection, and $v$
is a nonzerodivisor in it by the standard monomial basis.
After inverting $v$, solve for the last factor of the second product.
The additional equation $c_h=0$ just drops one of the other variables.
This exhibits $(R/(c_h))[1/v]$ as a localization of a polynomial ring,
so $D_h$ is integral. In particular every $c_h$ is prime in $R$.
The ring $R$ is normal by Lemma~\ref{lem:separated-products}
(strong $F$-regularity or rational singularities). Nagata's criterion
applied to the $c_h$ and the polynomial-ring localization above gives
factoriality in all characteristics.

In characteristic $p$, put $P=\prod H_\alpha$. The leading monomial
of $v(c_hP)^{p-1}$ has all exponents less than $p$. The Cartier trace
argument of Theorem~\ref{thm:artin-groebner} gives a map
$F_*(R/(c_h))\to R/(c_h)$ carrying $F_*v$ to $1$.
Since $(R/(c_h))[1/v]$ is regular, $R/(c_h)$ is strongly
$F$-regular \cite{TW}. At every point of $D_h$, the local ring of
$Y$ is $F$-finite and normal, its canonical class has index one, and
$c_h$ is a nonzerodivisor. By \cite[Theorem~4.9(2)]{HW}, strong
$F$-regularity of its quotient makes $(Y,D_h)$ divisorially
$F$-regular there. Theorem~3.3 of the same paper gives
$a(E;Y,D_h)>-1$ for every exceptional prime divisor with centre
in $D_h$, on every normal proper birational model.

In characteristic zero spread out as in Theorem~\ref{thm:sharp}.
The marked $c_h$ are defined by the augmentation and therefore
specialize with the fibres. Thus each prime Cartier divisor $D_h$
has strongly $F$-regular type. Since $D_h$ is a normal complete
intersection, it is Kawamata log terminal \cite{HW}.
The different on $D_h$ is zero: at each codimension-one point of
$D_h$ the quotient local ring is regular, and regularity of a
quotient by a nonzerodivisor there implies regularity of the ambient
local ring. Inversion of adjunction makes $(Y,D_h)$ purely log
terminal near $D_h$ \cite{IA}. Thus, in every characteristic, for
every exceptional prime divisor
$E$ centred in $D_h$ this yields
\[
    a(E;Y)=a(E;Y,D_h)+\operatorname{ord}_E(D_h)>-1+1=0,
\]
where $a$ denotes discrepancy. Every irreducible centre either meets
the smooth open chart where all $c_h$ are invertible or lies inside
one of the $D_h$. Hence every exceptional discrepancy is positive.

For $r<e^d$, the examples of Theorem~\ref{thm:sharp} have a
reducible fibre when height drops, and otherwise fail log canonicity
whenever normal. This excludes terminality. The sole additional
boundary is $(d,e,r)=(1,2,2)$. Let $B=k[u]/u^2$, take $G=0$,
and take the zero fibre of $Q=x_1y_1+x_2y_2$. In its four residue
coordinates $v_0$ and four first coefficients $w_0$, the two
equations are $Q(v_0)=0$ and $dQ_{v_0}(w_0)=0$. This fibre has
dimension six by Theorem~\ref{thm:planar}. The plane $v_0=0$ has
dimension four and is singular throughout: the differential of
the first equation vanishes and the two-row Jacobian has rank at
most one there. More explicitly, at the generic point of this plane
the second equation eliminates one coordinate of $v_0$. The first
equation becomes the quadratic form $Q$ restricted to the
three-dimensional polar hyperplane $w_0^\perp$, over the function
field of the plane. Its projective conic is smooth: the polar
orthogonal of the hyperplane is the line through $w_0$, and
$Q(w_0)\ne0$. Blowing up the zero section in this three-dimensional
smooth ambient space gives an exceptional conic of discrepancy
$(3-1)-2=0$ on the surface, in every characteristic.
\end{proof}

\section{Products of unequal degrees}\label{sec:unequal}

Let $d\ge1$, $n_b\ge2$, $N=\sum_{b=1}^s n_b$ and
$L=\operatorname{lcm}(n_1,\ldots,n_s)$. Give each variable in
block $b$ weight $L/n_b$. For
\[
 F=\sum_{b=1}^s\prod_{i=1}^{n_b}x_{bi},
 \qquad \rho=\sum_{b=1}^s n_b^{-d},
\]
the number $\rho$ measures the total density of one residue class per
block in $\Z^d$.

\begin{theorem}[Covering criterion]\label{mix:cover}
If there are $a_b\in\Z^d$ such that
\[
               \Z^d=\bigcup_{b=1}^s(a_b+n_b\Z^d),
\]
then for every finite local source $B$ of embedding dimension at
most $d$ with residue field $k$, the coefficient map of $F$ is
faithfully flat. All geometric fibres are integral complete
intersections of dimension $(N-1)\dim_k B$, strongly $F$-regular in
positive characteristic and rational in characteristic zero.
The same holds with nonzero scalar coefficients on the products
and arbitrary terms of weight less than $L$.
\end{theorem}
\begin{proof}
Scale one variable per block to remove the scalar coefficients.
First take the homogeneous zero fibre. Translate the cover so
$a_1=(n_1-1,0,\ldots,0)$ and reduce every representative into
$[0,n_b-1]^d$. Use standard monomials $t^\beta$ with the reduction
weight $w$ of Lemma~\ref{lem:separated-products}. Put
$\delta_{bi,j}=\mathbf1_{i\le (a_b)_j}$. Give the coefficient
$X_{bi,\beta}$ weight
\[
 \frac{M+b/s}{n_b}-Cw\cdot\beta
       -\frac{H}{n_b}\|n_b(\beta-\delta_{bi})+a_b\|^2 ,
 \qquad M\gg C\gg H>\max_b n_b .
\]
Clear denominators. The $C$ term selects exact index sums
$\sum_i\beta_i=\alpha$ before the quadratic comparison. For block
$b$ the sum of the vectors in the norms is $n_b\alpha$, so the
quadratic cost is at least $H\|\alpha\|^2$. Equality requires
\[
            \beta_i=(\alpha-a_b)/n_b+\delta_{bi}.
\]
It is attained in precisely the blocks covering $\alpha$.
Each index is nonnegative and bounded by $\alpha$ coordinatewise.
A strict cost excess is at least $H/n_b>1$, so the largest eligible
$b$ wins. These leading monomials are squarefree and disjoint,
since for fixed $b,i$ the index determines $\alpha$.

They omit the factors of $c=\prod_{i<n_1}X_{1i,0}$. Inverting $c$
eliminates the last factor in the first product. The argument of
Lemma~\ref{lem:separated-products} now gives a domain and a complete
intersection. The same trace splitting works with the positive
grading $L/n_b$ in place of total degree, proving strong $F$-regularity.

For perturbations and arbitrary targets filter by that grading.
The leading equations form a regular sequence, so their Koszul
syzygies lift, giving the full initial ideal and a domain.
In characteristic $p$, represent a nonzero element $u$ with nonzero
initial class $u_0$ in the graded quotient. Write $\Delta,\Delta_0$
for the products of the equations and of their highest parts.
For some $Q=p^e$, strong $F$-regularity and Fedder's criterion at
the graded origin give a term of $u_0\Delta_0^{Q-1}$ with each
exponent below $Q$. Multiply $u\Delta^{Q-1}$ by its complementary
monomial to reach $\prod X_{bi,\beta}^{Q-1}$. No term of larger
weight occurs, so Cartier trace gives a nonzero constant. The
complete-intersection colon identity makes the trace descend,
splitting $u$ after rescaling. This argument also applies to any
further positive weighted degeneration of the same kind.
Reduction as in Lemma~\ref{lem:separated-products} gives rational
singularities in characteristic zero. The initial ideals give
nonempty fibres of the stated dimension, so miracle flatness applies.
\end{proof}

\begin{theorem}[Density obstruction]\label{mix:density}
If $\rho<1$, one rectangular source of embedding dimension $d$
has a zero fibre that fails the expected complete-intersection
condition or fails $F$-purity in every positive characteristic.
At expected height, if normal, it fails log canonicity in every
characteristic. In particular $\rho\ge1$ is necessary for the
uniform conclusion of Theorem~\ref{mix:cover}.
\end{theorem}
\begin{proof}
Take a large multiple $T$ of $L$ and use
$B=k[t_1,\ldots,t_d]/(t_1^T,\ldots,t_d^T)$. Give each coefficient
weight $(T/n_b-|\beta|)_+$. The sum $U$ of the weights and the
sum $V$ of the lower bounds $(T-|\alpha|)_+$ on the weights
of the equations satisfy
\[
 U=\sum_b n_b\binom{T/n_b+d}{d+1}<
       \binom{T+d}{d+1}=V .
\]
The leading coefficients differ by $(1-\rho)/(d+1)!$.
Thus the product of the equations to power $p-1$ lies in the
ideal of coordinate $p$th powers, and Fedder's test applies at
expected height.

For the discrepancy calculation, multiply every coordinate weight
by $m$ and add one. Prescribe these as lower orders at the origin
in ordinary jets of length $k'=mT+1$. The cost is $mU+NT^d$ and
at least $mV$ scalar equations vanish identically. The zero jet
solves the rest. Writing $D=(N-1)T^d$, the centred jet dimension
is at least $k'D+m(V-U)-NT^d$, greater than $k'D$ for large $m$.
Apply the closed-point formula used in Theorem~\ref{thm:sharp}.
\end{proof}

\begin{corollary}[Exact criterion for a divisibility chain]\label{mix:chain}
If $n_1\mid n_2\mid\cdots\mid n_s$, the uniform conclusion of
Theorem~\ref{mix:cover} holds if and only if $\rho\ge1$.
\end{corollary}
\begin{proof}
Choose an uncovered class modulo $n_b$ at each step until the
lattice is covered. Each earlier class is a union of current classes.
While the cover is incomplete the classes chosen are disjoint and
have total density the corresponding partial sum. Thus the process
finishes when $\rho\ge1$. The converse is Theorem~\ref{mix:density}.
\end{proof}

For instance, degrees $2,4,4$ suffice in one direction. Replacing
any degree $n$ by $q^d$ copies of $nq$ subdivides its class exactly,
producing further equality cases.

\begin{corollary}[Sums of immanants]\label{mix:immanants}
For independent square matrices of sizes $n_j\ge2$ take any sum of
their irreducible immanants. The fibre conclusions of
Theorem~\ref{mix:cover} hold with $N=\sum_j n_j^2$ if the list with
each $n_j$ repeated twice admits a residue cover. This includes
$q$ immanants of size $n$ with $2q\ge n^d$ and all divisibility
chains with $2\sum_j n_j^{-d}\ge1$. Lower weighted terms are allowed.
\end{corollary}
\begin{proof}
By \cite[Theorem~B]{ImJets} each immanant has an integral initial
form consisting of two disjoint permutation products with unit
coefficients. Scale its weights so that the selected products in
all matrices have equal weight. The same weights on the coefficient
coordinates give this degeneration for the homogeneous system.
Apply Theorem~\ref{mix:cover} with the unused coordinates free and
then its filtered argument, first to the immanants and then to
the lower terms with weights $L/n_j$.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[Density without a residue cover]\label{q:density}
Does $\rho\ge1$ suffice for all the conclusions of
Theorem~\ref{mix:cover}, with no divisibility assumptions on
the degrees? For $d=2$, take one product of degree two, six of
degree three and three of degree six. Their densities add to
$1/4+6/9+3/36=1$. Every class modulo two meets every class
modulo three, so a residue cover is impossible. Does this sum
still have strongly $F$-regular coefficient fibres in every
positive characteristic?
\end{question}

\section{The cubic and the conjecture}
Let $I=(f_1,\ldots,f_c)\subset \Z[z_1,\ldots,z_n]$, with $I_{\C}$ nonzero and proper.
Write $b_I$ for the one-variable Bernstein--Sato polynomial of $I_{\C}$ in the convention
of Budur, Musta\c t\u a and Saito \cite{BMS}. For a non-Archimedean local field with
valuation ring $\mathcal O$, residue size $q$ and normalized Haar measure, the untwisted
local zeta function is
\[
 Z_I(s)=\int_{\mathcal O^n}\max_j |f_j(z)|^s\,dz .
\]
For the strong monodromy conjecture we take $\mathcal O=\Z_p$. If $s_0$ is a pole of order
$e$, the conjecture asserts that $\Re s_0$ is a root of $b_I$ of multiplicity at least
$e$, for every sufficiently large prime $p$ associated with the given input \cite{Mu}.
This is the whole-space, untwisted formulation.

\begin{theorem}\label{thm:main}
For every such $I$ and every $r\ge3$ one can construct an integer $h\ge r$ and a
polynomial $H$ over $\Z$ of degree at most three with the following properties.
\begin{enumerate}
\item In three blocks of variables $H$ is separately affine-linear, and is linear in the third block. Its homogeneous cubic part is $\sum_{g=1}^m a_g b_g c_g$, where all $3m$ variables are distinct. It has $r$ independent split quadratic summands.
\item $b_H(s)=(s+1)b_I(s+h)$. Over every characteristic-zero local field, each pole $s_0$ of $Z_I$ gives a pole $s_0-h$ of $Z_H$ of the same order. Apart from these, the only possible poles satisfy $q^{-s}=q$ and have order at most one.
\item Over every algebraically closed field $k$, every finite local $k$-algebra $B$ with residue field $k$ and embedding dimension at most two, and every $\gamma\in B$, the coefficient scheme $H_B^{-1}(\gamma)$ is a geometrically integral factorial complete intersection birational to affine space. The morphism $H_B$ is flat. Every fibre over an ordinary truncated power series algebra has terminal singularities in every characteristic.
\end{enumerate}
For every fixed $d\ge1$, one can further require a squarefree complete-intersection
initial ideal and factorial terminal geometric fibres over all coefficient algebras of
embedding dimension at most $d$, in every characteristic; the geometric fibres are also
strongly $F$-regular in positive characteristic, by Theorems~\ref{thm:sharp}
and~\ref{thm:terminal-sharp}. It suffices to take $r\ge\max(3,2^d)$. The strong monodromy
conjecture for all polynomial ideals is equivalent to its restriction to the polynomials
in this construction, even with that further requirement. The number of variables is
allowed to grow.
\end{theorem}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}\toprule
Input & Information on the cubic & Proof\\\midrule
A system of equations & Quadratic relations, with one disjoint cubic monomial per multiplication & \S\ref{sec:gates}\\
A pole of order $e$ & A translated pole of the same order, with the matching root multiplicity & \S\ref{sec:analytic}\\
Bounded embedding dimension & Disjoint leading quadrics in every length and characteristic & \S\ref{sec:frobenius}\\
Two infinitesimal directions & Factoriality for all lengths and all target values & \S\ref{sec:planar}\\
A finite local Gorenstein ring & Original solution count from two fibres of the same cubic & \S\ref{sec:counts}\\
\bottomrule\end{tabularx}
\end{center}

Musta\c t\u a proved both the Bernstein--Sato and Igusa identities for $\sum y_i f_i$, and
deduced the reduction of strong monodromy for ideals to its hypersurface case \cite{Mu}.
Stevens proved that every polynomial is stably equivalent to a cubic by adjoining split
quadratic forms \cite[Cor.~3.2]{Stevens}. We use separate variables for each
multiplication, track the valuation and Bernstein--Sato shifts, and prove factoriality for
the specified coefficient schemes.

The additional restrictions here prescribe every highest-degree monomial and
simultaneously control coefficient schemes at every length. The same integral equation
gives the two-fibre identity below. These restrictions concern affine polynomials.
Homogenization adds a fibre at infinity outside the statement.

\section{Multiplication gates and the leading form}\label{sec:gates}
\begin{proof}[Proof of Theorem~\ref{thm:main}, construction and geometry]
Evaluate all $f_i$ by a common division-free arithmetic circuit. Absorb additions and
scalar multiplications into integral affine forms in the inputs and preceding output
variables. At a multiplication gate $g$, with operands $L_g,M_g$ of this kind, introduce
three fresh variables $a_g,b_g,d_g$ and the equations
\[
 a_g-L_g=0,\qquad b_g-M_g=0,\qquad a_g b_g-d_g=0 .
\]
Impose one final affine equation for each output $f_i$. Evaluation in gate order gives a
unique lift of every input over every commutative ring. For $m$ gates this uses $k_0=3m$
auxiliary variables. It is harmless to insert a redundant gate if degree exactly three is
desired. Let $g_1,\ldots,g_M$ denote the listed equations, $M=c+k_0$, and let $v$ collect
inputs and auxiliary variables. Introduce $r$ pairs $x_j,y_j$ and set
\begin{equation}\label{eq:cubic}
 H(v,x,w,y)=\sum_{i=1}^{M}w_i g_i(v)+\sum_{j=1}^r x_j y_j,\qquad h=k_0+r .
\end{equation}
Use as first block the inputs, $d_g,a_g$ and $x_j$, as second block the $b_g$, and as
third block the multipliers $w_i,y_j$. Each cubic monomial is $a_g b_g w_{i(g)}$. Every
coefficient of a cubic monomial is one.

As coordinates use the successive gate errors, changing the sign of each product equation
if necessary. The transformation is triangular, has diagonal entries $\pm1$, and has a
polynomial inverse over $\Z$. Modulo the error coordinates, the final outputs equal
$f_i(z)$. Therefore the ideal $J=(g_i,x_j)$ in the base of the linear form
\eqref{eq:cubic} is carried by this transformation to
\begin{equation}\label{eq:J}
 (I,v'_1,\ldots,v'_h)\subset \Z[z_1,\ldots,z_n,v'_1,\ldots,v'_h].
\end{equation}
The same calculation gives a polynomial change of coordinates taking $H$ itself to
$\sum_{i=1}^c w'_i f_i(z)+\sum_{j=1}^h u_jv'_j$. Indeed each output differs from $f_i$ by
a linear combination of error coordinates with polynomial coefficients. Absorb those
coefficients times $w'_i$ into the gate multipliers. These two unitriangular coordinate
changes separate the source and all auxiliary variables over the integers.

For the geometry, apply Theorem~\ref{thm:planar} directly to
\eqref{eq:cubic} with $G=\sum_i w_i g_i$. The $r\ge3$ independent
pairs give flatness and integral factorial complete intersections for
every planar source. On the nonempty open where $x_1$ is a unit,
\[
 y_1=x_1^{-1}\Bigl(\gamma-G-\sum_{j=2}^r x_jy_j\Bigr)
\]
leaves all other coefficients free, proving rationality.
Theorem~\ref{thm:terminal-sharp} with $e=2$ gives terminality for
ordinary jets. For embedding dimension at most $d$, reserve $2^d$
pairs and absorb the rest into $G$. Lemma~\ref{lem:separated-products}
gives the squarefree initial complete intersection and strong
$F$-regularity in positive characteristic. Using all $r\ge\max\{3,2^d\}$
pairs gives factoriality and terminality by the same theorem.
\end{proof}

\section{Bernstein--Sato polynomials and poles}\label{sec:analytic}
\begin{proof}[Proof of Theorem~\ref{thm:main}, analytic identities]
The Cayley polynomial of $J$ is $H$. Musta\c t\u a's Theorem~1.1 \cite{Mu} gives
$b_H/(s+1)=b_J$. Budur, Musta\c t\u a and Saito prove $b_{(I,t)}(s)=b_I(s+1)$ for an
independent coordinate $t$ \cite[\S2.5]{BMS}. Applying this to \eqref{eq:J} yields the
claimed identity, including all multiplicities.

Put $T=q^{-s}$ and write $Z_I(T)$ for the rational function in $T$ when the local field
has characteristic zero. The following computation is also an identity of valuation
generating series without any rationality hypothesis. For $m\ge1$ let $p_m$ be the Haar
probability that $\operatorname{ord} I\ge m$, where $\operatorname{ord} I$ is the minimum
valuation of the generators. Then
\[
 Z_I(T)=1+(T-1)\sum_{m\ge1}p_m T^{m-1}.
\]
In \eqref{eq:J} the additional variables are independent, so $p_m(J)=q^{-hm}p_m$.
Conditional on the base variables, a uniform linear combination of the generators of $J$
is uniform on their image ideal. Away from the measure-zero common vanishing locus its
valuation equals the valuation of that ideal plus the valuation of a uniform scalar. Thus
\begin{equation}\label{eq:igusa}
 Z_H(T)=\frac{1-q^{-1}}{1-q^{-1}T}\,
 \frac{1-q^{-h}+q^{-h}(1-T)Z_I(q^{-h}T)}{1-q^{-h}T}.
\end{equation}
The first factor is the identity in \cite[Thm.~1.4]{Mu}. Polynomial triangular coordinate
changes preserve normalized Haar measure by bijectivity at every congruence level.

At $T=q^h$ the second factor has a removable singularity since $Z_I(1)=1$. All poles of
$Z_I$ have $|T|>1$ in characteristic zero, by the log-resolution formula (equivalently,
the congruence tails have exponential decay). At $T=q^h T_0$ for any such pole $T_0$, the
multiplier of $Z_I(q^{-h}T)$ in \eqref{eq:igusa} is regular and nonzero. Its order is
preserved. The remaining possible pole $T=q$ is at most simple since $h\ge3$.

On the Bernstein--Sato side the additional factor $s+1$ accounts for this pole. Thus the
strong multiplicity assertion for $H$ transfers both ways at each prime. The assertion for
all ideals includes the principal ideals defined by these cubics, which proves the
converse.
\end{proof}

\paragraph{Two boundaries.}
Take $I=(uv)$ and $H=uvw+\sum_{j=1}^3 x_jy_j$. Here $h=3$ without any gates. The input
zeta function is $((1-q^{-1})/(1-q^{-1}T))^2$ and $b_I(s)=(s+1)^2$ by the normal-crossings
formula. Hence $H$ has a double pole at $s=-4$ and $b_H(s)=(s+1)(s+4)^2$. More generally
the input $I=(z_1\cdots z_e)$ gives an order-$e$ pole and a root of multiplicity $e$ in
the restricted cubic family for every $e$. The number $r$ of extra split pairs can be
chosen independently of $e$.

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lcc@{}}\toprule Polynomial & Root of multiplicity two & Other roots\\\midrule
$uv$ & $-1$ & none\\
$uvw+x_1y_1+x_2y_2+x_3y_3$ & $-4$ & $-1$ (simple)\\\bottomrule\end{tabular}}
\caption{The three independent split pairs shift the input root by $-3$. The factor $s+1$ in the output Bernstein--Sato polynomial accounts for the remaining simple root. This example distinguishes translation of a root from a change in its multiplicity.}\label{fig:roots}
\end{figure}

There is also a family with exponentially many distinct roots. Take $I=(z^{2^m})$ and use
$m\ge1$ successive squarings. With three extra split pairs the circuit cubic has $6m+8$
variables, all cubic coefficients equal one, and $h=3m+3$. Its entire polynomial is
\[
 b_H(s)=(s+1)\prod_{j=1}^{2^m}\left(s+3m+3+\frac{j}{2^m}\right).
\]
For completeness, the monomial formula for $z^N$ follows by differentiating $z^{N(s+1)}$
exactly $N$ times. For minimality, put a Bernstein operator in the normal order $\sum
p_{ab}(s)z^a\partial_z^b$. The terms contributing to $z^{Ns}$ have $b-a=N$, so every
contributing falling factorial contains the $N$ factors obtained from $\partial_z^N$. This
proves divisibility in the reverse direction. Even the denominator $2^m$ occurs among the
roots.

The degree bound is optimal for this Bernstein--Sato transport up to integral translation.
An affine quadratic polynomial over $\C$ is smooth on its zero set, or has quadratic
normal form of rank $j$ times smooth directions at its singular locus. In the latter case
the Laplacian identity gives a Bernstein polynomial $(s+1)(s+j/2)$. Thus all its roots are
half-integers. The polynomial $z^3$ has root $-1/3$, and every integer translate still
lies outside $\tfrac12\Z$.

\section{Recovering solutions by counting two fibres}\label{sec:counts}
Let $R$ be a finite commutative local ring with maximal ideal $\mathfrak m$ and residue
field $\kappa$. Suppose its socle $\operatorname{Ann}(\mathfrak m)$ is one-dimensional
over $\kappa$ and choose $0\ne\sigma$ in this socle. This includes finite fields and all
quotients of discrete valuation rings by a positive power of the maximal ideal. Let $X$ be
the affine scheme cut out by the original equations and let $N_R(t)=\#\{H=t\text{ over
}R\}$.

\begin{theorem}\label{thm:count}
For the same polynomial \eqref{eq:cubic}, with $M+r=c+h$ linear multipliers, one has
\[
        N_R(0)-N_R(\sigma)=|R|^{c+h}\,\#X(R).
\]
\end{theorem}
\begin{proof}
Fix $(v,x)$. The map in $(w,y)$ is an additive homomorphism with image the ideal generated
by $g_i(v)$ and $x_j$. Every nonzero ideal in $R$ meets the socle: multiply by the last
power of $\mathfrak m$ giving a nonzero subideal. Since the socle is simple, each nonzero
image contains $\sigma$, so the fibres over $0$ and $\sigma$ have equal size. For the zero
image their difference equals the size $|R|^{c+h}$ of the entire multiplier space. This
case occurs precisely when $x=0$ and $v$ is the unique graph lift of a point of $X(R)$.
\end{proof}
For the example $I=(uv)$ over $R=\Z/p^m$ the right side is $p^{4m}(p^m+m(p-1)p^{m-1})$.
Over a field, use $\sigma=1$. Over $k[t]/t^m$, use $t^{m-1}$, so the two fibres correspond
to two target jets of the same morphism. The socle hypothesis has content: if its
dimension is at least two, then for each nonzero $\sigma$ in the socle there is a nonzero
ideal generated by an element on a different socle line. That linear fibre already
distinguishes the two targets although its coefficient ideal is nonzero.

\begin{corollary}\label{cor:critical-retract}
The scheme $X$ is a retract of $\Crit H$ over $\Z$. It is the fixed
subscheme for simultaneous scaling of all multipliers.
\end{corollary}
\begin{proof}
The multiplier derivatives impose $x=0$ and $g_i=0$, the graph of
$X$ with its gate coordinates. The remaining derivatives are linear
in the multipliers, so setting the multipliers to zero gives a section.
The multipliers generate the ideal of the fixed subscheme as the only
positive-weight coordinates. The argument commutes with base change.
\end{proof}

\section{Critical schemes of scalar cubics}\label{sec:extract}
Fix a finite-dimensional commutative $k$-algebra $B$. We determine
how many scalar cubics recover the entire critical scheme of the
$B$-valued cubic, including its nilpotents. We first treat an
arbitrary polynomial.

Fix a basis \(e_1,\dots,e_\ell\) of \(B\) over \(k\) and put \(S=k[X_{ij}:1\le i\le N,\;1\le j\le\ell]\). Write \(x_i=\sum_jX_{ij}e_j\in B\otimes_k S\). For \(F\in k[z_1,\ldots,z_N]\) let \(\operatorname{Crit}(F)\subseteq\mathbb A^N\) denote the subscheme defined by its first partials, without imposing \(F=0\). The \(B\)-jet scheme \(J_B X\) represents \(T\mapsto X(B\otimes_k T)\) on \(k\)-algebras \(T\). In particular \(J_B\operatorname{Crit}(F)\) is defined by all \(\ell N\) coefficient functions of \((\partial_iF)(x)\).

Given \(\lambda\in B^\vee=\operatorname{Hom}_k(B,k)\), let \(F_\lambda=\lambda(F(x))\), extending \(\lambda\) \(S\)-linearly. The \(B\)-module action on the dual is \((b\lambda)(u)=\lambda(bu)\). The ordinary chain rule now reads
\begin{equation}\label{diff}
 \frac{\partial F_\lambda}{\partial X_{ij}}=(e_j\lambda)\big((\partial_iF)(x)\big).
\end{equation}
For a family of functionals take the intersection of their critical schemes, with the sum of the defining ideals.
\begin{theorem}\label{criterion}
For \(\lambda_1,\ldots,\lambda_s\in B^\vee\), this intersection equals \(J_B\operatorname{Crit}(F)\) for every \(N,F\) if and only if
\(\sum_{\alpha=1}^s B\lambda_\alpha=B^\vee\). It is enough to test the equality for \(F=z_1z_2\). All equalities of ideals in the sufficient direction commute with extension of scalars.
\end{theorem}
\begin{proof}
Write \((\partial_iF)(x)=\sum_hG_{ih}e_h\). For each \(i\) the column of all derivatives of the \(F_{\lambda_\alpha}\) in \eqref{diff} is
\[
       \bigl(\lambda_\alpha(e_je_h)\bigr)_{(\alpha,j),h}\,(G_{ih})_h.
\]
The row span of this constant matrix is the \(k\)-span of all \(e_j\lambda_\alpha\). When it is \(B^\vee\), a left inverse over \(k\) recovers each \(G_{ih}\) in the derivative ideal, and the displayed identity gives the reverse inclusion. The same left inverse works after base change.

If the rows fail to span, some \(0\ne b\in B\) is killed by every row. For the split quadratic in two \(B\)-variables, the point \((b,0)\) belongs to every scalar critical locus by \eqref{diff}, while the \(B\)-valued gradient there is \((0,b)\). Thus the condition is necessary even on \(k\)-points for this particular test.
\end{proof}
A functional works alone precisely when \((a,b)\mapsto\lambda(ab)\) is nondegenerate. This is the defining Frobenius pairing. Scalar extraction does not increase the total degree, so the conclusion applies in particular to cubic potentials in arbitrary characteristic.

\begin{theorem}\label{quotient}
Put \(W=\sum_\alpha B\lambda_\alpha\) and \(I=W^\perp\subseteq B\). For every polynomial \(F\) in \(N\) variables, projection \(\pi:B^N\to (B/I)^N\) gives an equality of closed subschemes
\[
 \bigcap_\alpha \operatorname{Crit}(F_{\lambda_\alpha})
       =\pi^{-1}\bigl(J_{B/I}\operatorname{Crit}(F)\bigr).
\]
A linear section of \(B\to B/I\) identifies the left side with
\(J_{B/I}\operatorname{Crit}(F)\times\mathbb A_k^{N\dim_k I}\).
For \(F=xy\) the left side is the linear subspace \(I\times I\).
\end{theorem}
\begin{proof}
An element \(b\) lies in \(I\) precisely when \(\lambda_\alpha(ab)=0\) for every \(a\in B\) and every \(\alpha\). Hence \(I\) is the largest ideal contained in all the kernels. The rows in \eqref{diff} span \(I^\perp=(B/I)^\vee\), so the derivative ideal is generated by the coefficients of every \((\partial_iF)(x)\bmod I\). Evaluation commutes with projection to \(B/I\). These coefficients are the pullbacks of the defining equations of the indicated jet scheme. In coordinates from the linear section, the \(I\)-coordinates occur in none of the equations. For \(xy\) the two projected partials are the projected inputs in reverse order. If all functionals vanish, then \(I=B\): the quotient has only its zero point as a coefficient space and the whole ambient affine space is critical.
\end{proof}

For example take \(B=k[u,v]/(u,v)^2\) and read the coefficient of \(u\).
For \(h=h_0+h_u u+h_v v\), the three possible multiplication directions give
\[
\begin{array}{c|ccc}
  a & 1&u&v\\ \hline
  [u](ah)&h_u&h_0&0
\end{array}
\qquad
 B/kv\cong k[u]/u^2 .
\]
Thus \(I=kv\). The critical scheme for \([u](xy)\) is the entire coordinate plane spanned by \(x_v,y_v\). Reading \([v]\) as well recovers the two missing equations \(x_v=y_v=0\).

\subsection{The truncated polynomial ring}
Take \(e_j=t^j\) for \(0\le j<L\) and \(\lambda=[t^{L-1}]\). The matrix of the pairing is the reverse identity. Consequently
\[
 \frac{\partial [t^{L-1}] F(x(t))}{\partial X_{ij}}
    =[t^{L-1-j}](\partial_iF)(x(t)),\qquad 0\le j<L .
\]
A split pair \(xy\) therefore becomes \(L\) independent split pairs. At \(L=4\) the input and output coordinates can be read directly from the following matrix.
\begin{center}
\begin{tikzpicture}[x=.68cm,y=.53cm]
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
\pgfmathtruncatemacro{\v}{\i+\j==3?1:0}
\ifnum\v=1\fill[ink!15] (\j,-\i) rectangle ++(1,-1);\fi
\draw[black!30] (\j,-\i) rectangle ++(1,-1);
\node at (\j+.5,-\i-.5){\(\v\)};}}
\foreach \j in {0,...,3}{\node[above] at (\j+.5,0){\(y_{\j}\)};\node[left] at (0,-\j-.5){\(x_{\j}\)};}
\node[anchor=west] at (4.75,-1.9) {\(\displaystyle [t^3]xy=x_0y_3+x_1y_2+x_2y_1+x_3y_0.\)};
\end{tikzpicture}
\end{center}
\subsection{How many scalar extractions are required?}
\begin{theorem}\label{soc}
Write \(B=\prod_i B_i\) as a product of local algebras, with maximal ideals \(\mathfrak m_i\), residue fields \(K_i\), and socles \(S_i=\operatorname{Ann}_{B_i}(\mathfrak m_i)\). The minimum number of scalar functionals in Theorem~\ref{criterion} is
\[
                         \max_i\dim_{K_i}S_i .
\]
A family works precisely when its restrictions span \(\operatorname{Hom}_k(S_i,k)\) over \(K_i\) for every \(i\). In particular, for a local algebra with residue field \(k\), a minimal family restricts to a basis of the dual socle.
\end{theorem}
\begin{proof}
On each local factor, the annihilator of \(\mathfrak m_i B_i^\vee\) in the evaluation pairing is \(S_i\). Thus restriction identifies \(B_i^\vee/\mathfrak m_i B_i^\vee\) with \(\operatorname{Hom}_k(S_i,k)\). For every finite field extension \(K/k\), a nonzero \(k\)-functional on \(K\) gives a \(K\)-basis of \(\operatorname{Hom}_k(K,k)\): multiplication by a nonzero element of \(K\) is bijective, and the two spaces have equal dimension over \(k\). Hence \(\dim_{K_i}\operatorname{Hom}_k(S_i,k)=\dim_{K_i} S_i\), including inseparable extensions. Nakayama's lemma gives the local minima. The factor idempotents separate components, so the generating lists may be padded with zeros and combined slot by slot.
\end{proof}
For \(B=k[u,v]/(u,v)^2\times k[t]/(t^4)\) the socle dimensions are two and one. Two functionals suffice on the product: pair \([u]\) on the first factor with \([t^3]\) on the second, and pair \([v]\) on the first with zero on the second. The first socle proves minimality.

\begin{corollary}[Jets of every affine scheme inside critical loci]\label{crit:fixed}
For every affine $k$-scheme $X$ of finite type and every finite
$k$-algebra $B$, the scheme $J_B X$ is a retract and the
multiplicative-group fixed subscheme of the common critical scheme
of $\max_i\dim_{K_i}S_i$ scalar polynomials of degree at most three.
For a Frobenius algebra one cubic suffices. The number is optimal
for recovery of the full critical jet scheme by scalar extraction
uniformly in the input.
\end{corollary}
\begin{proof}
Choose equations for $X$ and use the gate construction over $k$.
Apply Theorems~\ref{criterion} and~\ref{soc} to $H$. Under
simultaneous multiplier scaling all multiplier coefficients have
weight one. Their vanishing gives exactly $J_B X$ by
Corollary~\ref{cor:critical-retract}. Setting them to zero is the
retraction. The split pair in $H$ already detects a deficient
family of scalar functionals.
\end{proof}

\section{Exponential sums and twisted local zeta functions}\label{sec:phases}

Let $f$ be a single polynomial. We can retain its value as the output of the circuit, so
that it also retains its role as the phase of an exponential sum. In the notation of
\S\ref{sec:gates}, let $F$ be the final affine output, let $e_1,\ldots,e_{3m}$ be the
private equations for the $m$ multiplication gates, and introduce $r$ independent split
pairs. The polynomial
\[
 P=F+\sum_{i=1}^{3m}w_i e_i+\sum_{j=1}^r x_jy_j,\qquad h=3m+r,
\]
is separately affine-linear in the same three blocks. Its degree-three part is again the
sum of disjoint squarefree monomials. In the gate-error coordinates $v$, the identity
$F(z,0)=f(z)$ gives $F(z,v)-f(z)=\sum_i v_iD_i(z,v)$. Translating the gate multipliers by
the $D_i$ yields an invertible polynomial change of coordinates over the coefficient ring,
taking $P$ to
\begin{equation}\label{eq:direct-phase}
 f(z)+\sum_{i=1}^h u_i v_i .
\end{equation}
The transformation fixes $z$. This construction works over every commutative ring.

\begin{theorem}\label{thm:phases}
Let $R$ be a finite commutative ring with identity, let $\psi:(R,+)\to\C^\times$ be an
additive character, and put
\[
 D_\psi=\{a\in R:\psi(ab)=1\text{ for every }b\in R\}.
\]
Writing $\mathbb E_R$ for the uniform average over all input variables of its argument, one has
\[
 \mathbb E_R\,\psi(P)=
 \left(\frac{|D_\psi|}{|R|}\right)^h\mathbb E_R\,\psi(f).
\]
Now take $f\in\mathcal O[z]$ nonzero, where $\mathcal O$ is the valuation ring of a
non-Archimedean local field, $\pi$ a uniformizer, and $q$ the residue cardinality. For
every nontrivial continuous character $\chi$ of $\mathcal O^\times$ of conductor $c\ge1$,
the twisted integrals satisfy
\begin{equation}\label{eq:twist-scaling}
 Z_P(s,\chi)=q^{-hc}Z_f(s+h,\chi).
\end{equation}
Here $c$ is the smallest positive integer with $\chi(1+\pi^c\mathcal O)=1$. The angular
component of $t\ne0$ is $\operatorname{ac}(t)=t\pi^{-\operatorname{ord}(t)}$, and the
integrand is $\chi(\operatorname{ac}(f))|f|^s$, assigned value zero at $f=0$. The local
identity holds initially for $\Re(s)>0$ and throughout any common meromorphic continuation.
\end{theorem}

\begin{proof}
The coordinate change in \eqref{eq:direct-phase} is a bijection on $R$-points. For fixed
$u$, the sum over $v$ of $\psi(uv)$ vanishes unless $u\in D_\psi$, in which case every
summand is one. Independence gives the finite-ring formula. In particular, for a character
of exact conductor $m\ge1$ on $R=\mathcal O/\pi^m$, the multiplier is $q^{-hm}$.

For the local identity suppose $h\ge1$, the case $h=0$ being immediate. Fix $z$ with
$f(z)=\pi^j a$ for $a\in\mathcal O^\times$. For almost every $u$, write
$t=\min_i\operatorname{ord}(u_i)$. Conditional on $u$, the scalar $\sum u_iv_i$ is uniform
on $\pi^t\mathcal O$. If $t\le j$, then $P$ is uniform on that same ideal, and the
integral of the nontrivial unit character on each valuation shell is zero. If $t>j$, the
valuation of $P$ is $j$ and $\pi^{-j}P$ is uniform on $a(1+\pi^{t-j}\mathcal O)$. The
character integral on that coset vanishes for $t-j<c$ and equals $\chi(a)$ for the
normalized coset measure when $t-j\ge c$. The latter event has probability $q^{-h(j+c)}$.
Thus the conditional integral is
\[
 q^{-h(j+c)}q^{-js}\chi(a)=q^{-hc}|f(z)|^{s+h}\chi(\operatorname{ac} f(z)).
\]
Integration over $z$ proves \eqref{eq:twist-scaling}. Equivalently, averaging the
conductor-$m$ additive formula over unit multiples of a primitive additive character with
coefficient $\chi^{-1}$ isolates the shell $j=m-c$ by primitive Gauss-sum orthogonality.
\end{proof}

For the trivial character the exact relation takes a different form. Write
$A_m(f)=\Pr(\operatorname{ord}f\ge m)$, $B_f(T)=\sum_{m\ge0} A_m(f)T^m$ and $U=q^{-h}T$.
Averaging a primitive additive character of conductor $m$ over the units gives $(q
A_m(f)-A_{m-1}(f))/(q-1)$ for $m\ge1$. Applying Theorem~\ref{thm:phases} and summing in
$m$ gives
\[
 (q-T)B_P(T)=(q-U)B_f(U),\qquad
 1-TZ_P(T)=\frac{(1-T)(1-q^{-1}U)}{(1-q^{-1}T)(1-U)}
 (1-U Z_f(U)).
\]
In characteristic zero, a pole $U_0$ of $Z_f$ has $|U_0|>1$. For $h\ge1$ its translate
$T=q^hU_0$ has the same order, except that $U_0=q$ loses exactly one order. A simple pole
at $U_0=q$ therefore has no pole at its translate.

For complex coefficients, write $\widetilde b_f=b_f/(s+1)$ for a nonconstant $f$. The
reduced Bernstein--Sato polynomial satisfies
\[
 \widetilde b_P(s)=\widetilde b_f(s+h).
\]
Indeed M.~Saito's Thom--Sebastiani formula for reduced Bernstein--Sato polynomials applies to the sum with an Euler homogeneous function in independent variables. The reduced polynomial of the split form of rank $2h$ is $s+h$. Its single simple root translates the roots of $\widetilde b_f$ by $-h$ with their multiplicities. The local identities give the global one by taking least common multiples, since a singular point on the zero fibre of \eqref{eq:direct-phase} has $u=v=0$ and lies over a singular zero of $f$. See \href{https://doi.org/10.1007/s13163-023-00478-x}{Casta\~no Dom\'inguez and Narv\'aez Macarro, Theorem~1.2} for the reduced Thom--Sebastiani formula.

Consequently the cubic test class also suffices for the pole-to-root assertion for
principal polynomials with all unit characters, including its pole-order version. For
$\chi\ne1$, every pole translates with full order by \eqref{eq:twist-scaling}. For the
trivial character, a failure supported at $U_0=q$ survives translation because its pole
order and its Bernstein root multiplicity both drop by one. At every other pole the order
is preserved, and the translated reduced Bernstein root has multiplicity at most the
original full multiplicity. The reverse implication for a conjecture quantified over all
polynomials follows by restriction to the cubic class.

The pole orders depend on the lower terms of the cubic, which
carry the entire input ideal. A reduction to homogeneous cubics
would also have to control the contribution from infinity.

\par\Needspace{8\baselineskip}
\begin{question}[A homogeneous test at the vertex]\label{q:vertex}
Can the strong monodromy conjecture for ideals be reduced to
homogeneous cubics at the cone vertex? More precisely, given
$I$, can one construct a homogeneous cubic $C$ over $\mathbb Z$
and $h\ge0$ so that each pole $s_0$ of order $e$ for $I$ gives
a pole of order at least $e$ at $s_0-h$ for $C$ on
$(p\mathbb Z_p)^N$, with
\[
 \operatorname{mult}_{\Re s_0-h} b_{C,0}
       \le \operatorname{mult}_{\Re s_0} b_I
\]
for almost all primes? Homogenization on a unit chart alone
gives no such control at the vertex.
\end{question}

\end{document}